\documentclass[12pt,letterpaper]{article}
\usepackage{mathrsfs}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsfonts}
\usepackage{mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm,enumitem}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[
  backend=biber,
  style=alphabetic,
  sorting=nyt,
  maxnames=99,
  giveninits=true,
  doi=true,
  url=false,
  isbn=false,
  eprint=true
]{biblatex}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\NID}{\mathsf{NID}}
\newcommand{\N}{\mathbb N}
\newcommand{\CZF}{\mathsf{CZF}}
\allowdisplaybreaks[1]
\newcommand{\ZFC}{\mathsf{ZFC}}
\newcommand{\Ord}{\mathsf{Ord}}
\newcommand{\OO}{\mathcal O}
\newcommand{\vv}[1]{[\![#1]\!]}
\newcommand{\ch}[1]{\check{#1}}
\newcommand{\dir}{\mathord{\uparrow}}
\newcommand{\Bin}{\mathsf{Bin}}
\newcommand{\app}{\mathbin{{}^{\smallfrown}}}
\newcommand{\RRS}{\mathsf{RRS}}
\newcommand{\uREA}{\mathsf{uREA}}
\newcommand{\src}{\operatorname{src}}
\newcommand{\tgt}{\operatorname{tgt}}
\newcommand{\cl}{\mathsf{Cl}}
\newcommand{\sg}{\mathsf{Gen}}
\newcommand{\Tr}{\mathcal{T}}
\newcommand{\Mk}{\mathcal{M}}
\title{Separating elementary and finitary\\non-deterministic inductive definitions}
\author{Zhenyu Sun}
\date{}
\hypersetup{pdfauthor={Zhenyu Sun},pdftitle={Separating elementary and finitary non-deterministic inductive definitions}}

\begin{document}
\maketitle
\begin{abstract}
Assuming the consistency of $\ZFC$, we prove that constructive Zermelo--Fraenkel set theory does not prove elementary non-deterministic inductive definitions, and that adding the elementary principle does not yield the finitary one. Both separations persist with union-closed regular extension, strong multiple choice and the Relation Reflection Scheme.

In a topological interpretation, no set of pruned subsets of the binary tree refines every pruned tree through its root. A different interpretation validates elementary generation, yet a fixed countable system of binary rules has no generating set. The decisive difference is visible in a projection. A witness for a unary premise carries its successor along the projection. Combining witnesses for a binary premise would force a monotone section of a finite poset map that has none. A common refinement argument verifies Fullness in both interpretations.
\end{abstract}
\tableofcontents
\clearpage
\section{Introduction}

Suppose that every node of a binary tree has a child in the tree. How many such trees are needed to refine all the others? If we work in classical set theory, we may take all the trees, or just the paths when we refine through the root. In constructive Zermelo--Fraenkel set theory ($\CZF$), the power set and a choice of successive children are both problematic. Allowing a refining tree to branch leaves a more delicate question. Can a set of branching witnesses suffice?

\subsection{Generation through a point}

Work internally with a set $S$ and a set $R$ of pairs $(A,B)$ of subsets of $S$. A subset $M\subseteq S$ is closed if
\begin{equation*}
   (A,B)\in R,\quad A\subseteq M
     \quad\Longrightarrow\quad (\exists y\in B)\ y\in M.
\end{equation*}
Write $\cl_{S,R}(M)$ for the conjunction of containment and closure.
A set $G$ generates if all its members are closed and
\begin{equation}\label{eq:gen}
  \forall M\ \bigl(\cl_{S,R}(M)\ \longrightarrow\
  (\forall x\in M)(\exists g\in G)\ (x\in g\land g\subseteq M)\bigr).
\end{equation}
Write $\sg_{S,R}(G)$ for the full condition. The axiom $\NID_k$ requires such a $G$ when every premise is an image of a list of length $k$, with repetitions allowed. The finitary axiom $\NID_{<\omega}$ allows lists of arbitrary finite length.

We call the case $k=1$ \emph{elementary}. The case $k=2$ includes singleton premises but excludes the empty premise. The finitary principle allows the empty list. We use generation through one specified element throughout. Define $\Bin$ to be the assertion of generation for the rules
\begin{equation*}
                \{s\}\ \Longrightarrow\ \{s\app0,s\app1\}
                  \qquad(s\in 2^{<\omega}),
\end{equation*}
where $s\app b$ appends the bit $b$ to $s$. A closed subset for these rules is called pruned. It need not contain the prefixes of its members.

Van den Berg~\cite[\S8]{B} conjectured that $\CZF$ does not prove elementary NID and that elementary NID does not imply finitary NID. Hirata, Ishihara, Kawai and Nemoto~\cite[Proposition~20]{H} identify finitary NID with binary NID over elementary constructive set theory. Our counterexamples use fixed countable systems. For the second separation we need only the direct implication $\NID_{<\omega}\Rightarrow\NID_2$.

\begin{theorem}\label{main}
If $\ZFC$ is consistent, then
\begin{equation*}
     \CZF\nvdash\NID_1,\qquad
     \CZF+\NID_1\nvdash\NID_{<\omega}.
\end{equation*}
Both conclusions persist on adding union-closed regular extension, strong multiple choice and the Relation Reflection Scheme to the respective base theories.
\end{theorem}

More precisely, we give two interpretations. Both validate these three additional principles. They also validate the following assertions.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The tree interpretation $\Tr$ satisfies weak excluded middle and $\neg\Bin$.
\item The marked-set interpretation $\Mk$ satisfies $\NID_1$ and $\neg\NID_2$. A witnessing rule system can be chosen computable, with exactly two distinct outputs per rule and at most three rule incidences per atom.
\end{enumerate}
The negative statements are internal negations. In each case every nonempty open fails to force the existence of a generating set for the indicated system. The set-sized interpretations use one strongly inaccessible cardinal. Section~\ref{class} gives the separate argument in ordinary $\ZFC$, formula by formula. Numbered citations refer to the preprints listed in the bibliography when available.

\subsection{From a single request to iterated requests}

Fullness asks for a set of total relations from $a$ to $b$ refining every such relation by inclusion. It bounds the answers to a family of requests fixed by $a$. In a pruned tree an answer creates a new request. Elementary NID implies Fullness~\cite[Proposition~3.1]{B}, but it must also accommodate this iteration. In the other direction a binary rule can require two independently obtained answers to be used together. This is the distinction detected by $\Mk$.

A positive result helps locate the obstruction. Relativised dependent choice implies finitary NID~\cite[Corollary~7.4]{B}. Our separations persist when one can reflect serial relations to sets of possible successors. The global scheme extends a given set to one on which the relation is serial. In the marked-set interpretation each set is contained in a union-closed regular set $U$ with a further property. Every serial relation on any subset of $U$ can be reflected through any of its starting points to a member of $U$. This bound suffices for elementary generation. The analogous bound for relations with two inputs would imply binary generation. We prove these implications in Lemma~\ref{arity} and distinguish the two bounds in Section~\ref{unary}.

The common argument of Section~\ref{universe} bounds the coefficients of refinements before a relation is given. In Sections~\ref{sec:points}--\ref{diag} the first space supplies many interchangeable sources for a request. A neighbourhood can prescribe only finitely many outgoing arrows at a source. After a generating family has been fixed we can therefore thin a new tree, depth by depth, without changing the memberships in an old generator.

Sections~\ref{tower} and~\ref{unary} exploit a different feature of projections. An answer for an individual witness can be transported from a lower point in its fibre. Two witnesses may have come from different lower points. In that case the existence of a common answer imposes an order constraint on the fibre. Section~\ref{relations} translates the resulting separations into statements about relations.

\section{Names and simultaneous refinement}\label{universe}

A generator must be chosen from a set fixed in advance. We shall enforce this restriction geometrically. In each space there are projections onto small spaces of coordinates. One name can use only a small part of the geometry, whereas a quantified variable ranges over names with arbitrarily large supports.

\subsection{Supported truth values}

For the set-sized constructions work in $\ZFC$ with a strongly inaccessible cardinal $\kappa$. Call a set \emph{small} if its cardinality is less than $\kappa$. In either construction write $T$ for the space in use. The projections $\pi_D:T\to T_D$ onto small supports are continuous open surjections. They factor through larger supports by maps of the same kind. Any small family of supports has a common small enlargement. The space $T_D$ and its topology are small. Every basic open of $T$ is \emph{supported}, that is, of the form $\pi_D^{-1}O$ for some small $D$ and some open $O$ of $T_D$.

Inverse image along a continuous open map commutes with interior. Indeed an open neighbourhood in the inverse image projects to an open neighbourhood in the given subset, and continuity gives the reverse inclusion. Thus pullback preserves Heyting implication and arbitrary meets as well as joins. In particular supported opens are closed under the Heyting operations and small meets and joins, by passing to a common support.

By recursion through $\kappa$, form names $a$ as small sets of pairs $(u,U)$ of earlier names and supported opens. Name rank counts only the nesting of names. Every name has a common small support for the coefficients of all its subnames, including itself. We call this a hereditary support. A small family of names has ranks bounded below $\kappa$, so it can itself be used as the entries of a name. We write $\ch a$ for the check name of a hereditarily small set, constructed recursively with all weights equal to $T$.

Use the full Heyting algebra $\OO(T)$, with unions for joins and interiors of intersections for meets. The value $U\Rightarrow V$ is the interior of $(T\setminus U)\cup V$.
Use the ordinary Heyting membership and equality recursions
\begin{align*}
 \vv{x\in a}&=\bigvee_{(u,U)\in a} U\wedge\vv{x=u},\\
 \vv{a=b}&=
  \bigwedge_{(u,U)\in a}(U\Rightarrow\vv{u\in b})
  \ \wedge\
  \bigwedge_{(v,V)\in b}(V\Rightarrow\vv{v\in a}).
\end{align*}
Connectives are interpreted in $\OO(T)$ and unbounded quantifiers by joins and meets over the whole name domain. Write $W\Vdash\varphi$ when $W\subseteq\vv{\varphi}$. In particular an existential statement holds on an open iff it has witnesses on an open cover. This use of the full algebra is compatible with the restriction on name coefficients.

Reflexivity follows by name induction.
Symmetry is built into the recursion. For transitivity expand $\vv{a=b}\wedge\vv{b=c}$, successively transporting an entry of $a$ to one of $b$ and one of $c$. The two equalities of the lower entries compose by the induction hypothesis on the three ranks.
This proves one inclusion and reversing the argument proves the other. Expanding membership now gives substitution in either argument.
Formula induction gives substitution also under implication and quantifiers, by restricting both sides to the open of equality.
The usual rules of intuitionistic first-order logic with equality are therefore sound. In particular
\begin{align}
 \vv{\exists x\in a\ \varphi(x)}
   &=\bigvee_{(u,U)\in a}U\wedge\vv{\varphi(u)},\nonumber\\
 \vv{\forall x\in a\ \varphi(x)}
   &=\bigwedge_{(u,U)\in a}(U\Rightarrow\vv{\varphi(u)}).
 \label{bounded}
\end{align}
For the existential formula expand membership, use substitution in one direction and the entry itself in the other. For the universal formula test the implication on each open of membership and use the same expansion. In particular bounded truth with parameters supported by $D$ is pulled back from $T_D$, by the open projection property and the atomic recursion. This assertion includes equality of arbitrary names with common hereditary support $D$. No such assertion is made about unbounded truth.

\subsection{The elementary set operations}
Extensionality follows from the equality equation. The empty name, the name with entries $a,b$ weighted by the whole space, and
\begin{equation*}
 \{(v,U\cap V):(u,U)\in a,\ (v,V)\in u\}
\end{equation*}
give Empty Set, Pairing and Union. Constant finite ordinals and $\check\omega$ give Strong Infinity. In detail $\check\omega$ is inductive, and every name forced inductive on $W$ contains each constant finite ordinal on $W$ by external induction, so it contains $\check\omega$ there by~\eqref{bounded}. Set Induction for an arbitrary formula follows by induction on name rank on each open forcing the induction step, applying the universal equation in~\eqref{bounded} to its entries. Bounded Separation replaces each weight $U$ of $u$ by $U\cap\vv{\varphi(u)}$, a supported open by the support calculation above.

\subsection{A bound independent of the witnesses}

The key quantifier in Fullness is the existential quantifier for a family of relations. It precedes the universal quantifier over the relation to be refined. Accordingly we fix a stock of possible weights using only the input names. Given a cover later, we shall choose some of those weights and a neighbourhood on which they give the required witnesses.

Let $\lambda<\kappa$ be an uncountable regular cardinal. Let $\mathcal H$ be a small family of supported opens containing $T$ and closed under binary intersections. Write $D(\lambda,\mathcal H)$ for the names of rank below $\lambda$ having hereditarily fewer than $\lambda$ entries at each node and using only coefficients from $\mathcal H$. There are fewer than $\kappa$ such names. Indeed the power set operation at a successor step and unions at the limit steps of the construction through $\lambda$ preserve smallness. Their number may exceed $\lambda$.

\begin{definition}\label{criterion}
The pair $(\lambda,\mathcal H)$ admits \emph{simultaneous refinement} if the following holds. Let $t$ belong to a basic open $W$, and take $\sigma_i\in\mathcal H$ for $i\in I$ with $|I|<\lambda$. Suppose that for each $i$ the opens $U_{ih}$, $h\in H_i$, cover $W\cap\sigma_i$. There must be a basic open $V$ with $t\in V\subseteq W$ and a list of fewer than $\lambda$ triples $(i,h,Q)$, $Q\in\mathcal H$, such that
\begin{align}
 V\cap Q&\subseteq \sigma_i\cap U_{ih} &&\text{for each listed triple},\label{patch}\\
 V\cap\sigma_i&\subseteq\bigcup\{Q:(i,h,Q)\text{ is listed for some }h\}
 &&\text{for each }i.\label{rows}
\end{align}
\end{definition}

Condition~\eqref{patch} keeps each answer valid, and~\eqref{rows} keeps every active request covered. The order of choice is essential. The same $V$ must work in all rows, but it can depend on the covers. The coefficients $Q$ must come from $\mathcal H$, even when $V$ does not.

Recall two formulations of smallness in constructive set theory. An inhabited transitive set $U$ is \emph{regular} if for every $a\in U$ and total relation $R\subseteq a\times U$ there is $b\in U$ with
\begin{equation}\label{both}
  (\forall x\in a)(\exists y\in b)\ xRy
  \quad\land\quad
  (\forall y\in b)(\exists x\in a)\ xRy.
\end{equation}
The axiom $\uREA$ requires every set to be contained in such a $U$ closed under unions~\cite{AIN}. A set $U$ is a \emph{collection family} if for every $a\in U$ and surjection $f:Z\to a$ there are $Y\in U$ and $h:Y\to Z$ with $fh$ surjective. We index a family of sets by its members. In this notation strong multiple choice says that every set belongs to a collection family~\cite[Definition~6.1 and Proposition~6.2]{M}.

\begin{proposition}\label{common}
Suppose that for every finite tuple of names there is a pair as in Definition~\ref{criterion} for which each name in the tuple is everywhere equal to a member of $D(\lambda,\mathcal H)$. Then the interpretation validates $\CZF$, $\uREA$ and strong multiple choice. For each pair admitting simultaneous refinement the name
\begin{equation}\label{pool}
    U=\{(y,T):y\in D(\lambda,\mathcal H)\}
\end{equation}
is a union-closed regular set and a collection family.
\end{proposition}
\begin{proof}
We use the entry equations~\eqref{bounded} throughout. Whenever we use Definition~\ref{criterion} we may restrict to a basic open $W$. In each application write $a=\{(a_i,\sigma_i):i\in I\}$ in the indicated form, replacing a name by an equal one if necessary.

\emph{Strong Collection.} Suppose $W$ forces $(\forall x\in a)\exists y\,\varphi(x,y)$. Use the covers $U_{iy}=\vv{\varphi(a_i,y)}$ indexed by names. At each $t\in W$ take the list from Definition~\ref{criterion}. Form $b$ with entries $(y,Q)$ for the listed triples $(i,y,Q)$. This is a name by regularity of $\kappa$, even when the chosen names have ranks above $\lambda$. On $V$, equation~\eqref{rows} supplies an answer for each active entry of $a$. Conversely~\eqref{patch} gives a source in $a$ for every active entry of $b$. These are the two clauses of Strong Collection, and the neighbourhoods $V$ cover $W$.

\emph{Fullness.} For given $a,b$ use a common pair $(\lambda,\mathcal H)$ and write $b=\{(b_j,\beta_j):j\in J\}$. Before considering a total relation form, for each table $F\in\mathcal P(\mathcal H)^{I\times J}$ in the metatheory, the name
\begin{equation*}
 R_F=\{(\langle a_i,b_j\rangle,\sigma_i\cap\beta_j\cap Q):
                        i\in I,\ j\in J,\ Q\in F_{ij}\}.
\end{equation*}
Here and below pairs of names denote internal ordered pairs. There are fewer than $\kappa$ tables, since $I,J,\mathcal H$ are small. Write $\mathrm{Tot}_{a,b}(P)$ for the bounded condition that $P\subseteq a\times b$ and every $x\in a$ has an image in $b$ under $P$. Use the single name
\begin{equation*}
            \mathcal C_{a,b}=\{(R_F,\vv{\mathrm{Tot}_{a,b}(R_F)}):F\text{ a table}\}.
\end{equation*}
The weights here are supported by the bounded truth calculation. They need not lie in $\mathcal H$.

If $W$ forces that $R$ is such a relation, use the row covers
\begin{equation*}
 U_{ij}=\beta_j\cap\vv{\langle a_i,b_j\rangle\in R}.
\end{equation*}
For a chosen $t\in W$ let $F_{ij}$ consist of the $Q$ listed with $i,j$. On $V$ each active input has a matching output by~\eqref{rows} and~\eqref{patch}, and each active pair belongs to $R$. In particular $V$ lies in the weight of $R_F$ in $\mathcal C_{a,b}$. To see why repetitions in the domain are harmless, restrict to any open on which $x=a_i$ and $\sigma_i$ holds. The witness in row $i$ is also an answer at $x$ by substitution. Such opens cover the truth of $x\in a$. No row needs to be chosen canonically from an equality class.

Internally, form the set of ranges of members of a full family by bounded Separation and functional Replacement, which follows from Strong Collection. Whenever $(\forall x\in a)(\exists y\in b)\varphi(x,y,u)$, Strong Collection applied to witnesses $\langle x,y\rangle$ produces a total relation of satisfactory pairs. The range of a refinement in the full family belongs to the fixed set of ranges and satisfies both clauses of Subset Collection. This argument allows unbounded $\varphi$.

\emph{Regularity.} The name~\eqref{pool} contains the empty name and is transitive by construction. The name for a union uses intersections of two weights and fewer than $\lambda$ entries by regularity of $\lambda$. Now let $a\in U$ and work locally with a representative $a\in D(\lambda,\mathcal H)$. If $R$ is total from $a$ to $U$ on $W$, take
\begin{equation*}
 U_{iy}=\vv{\langle a_i,y\rangle\in R},\qquad y\in D(\lambda,\mathcal H).
\end{equation*}
The construction for Strong Collection gives~\eqref{both}. This time the resulting name $b$ belongs to $D(\lambda,\mathcal H)$, since all chosen $y$ lie there and their ranks have a common bound below $\lambda$. The crucial point is that the weights are $Q$ themselves. Intersecting them with $V$ could take the name outside this family.

\emph{Multiple choice.} On a basic $W$ forcing a surjection $f:Z\to a$, cover row $i$ by the opens $\vv{z\in Z\land f(z)=a_i}$ indexed by names $z$. Enumerate the selected triples as $(i_\xi,z_\xi,Q_\xi)$ for $\xi<\mu<\lambda$. Use the names
\begin{equation*}
 Y=\{(\ch\xi,Q_\xi):\xi<\mu\},\qquad
 h=\{(\langle\ch\xi,z_\xi\rangle,Q_\xi):\xi<\mu\}.
\end{equation*}
The check ordinals used here belong to $D(\lambda,\mathcal H)$ and are pairwise distinct everywhere. Thus $Y\in U$ and on $V$ the second name is a function from $Y$ to $Z$. Each active $\ch\xi$ has the unique value $z_\xi$ by distinctness and substitution, and~\eqref{patch} forces $f(z_\xi)=a_{i_\xi}$ there. Hence $fh$ is onto by~\eqref{rows}. Only the domain of the refinement has to belong to $U$.

Every given set belongs to some such $U$ by hypothesis and so is also a subset of it by transitivity.
\end{proof}

\subsection{Reflection for definable relations}\label{fusion}

Aczel's Relation Reflection Scheme $\RRS$~\cite{A} says that if $R$ is a serial relation on a definable class $X$, each set $a\subseteq X$ is contained in a set $b\subseteq X$ on which $R$ is serial. Parameters are allowed. This is the set-of-starting-points formulation in~\cite[Remark~5.6]{AIN}. Given reflection from one point at a time, Strong Collection gathers a set of reflecting sets covering the prescribed starting points, and their union is again serial. In our spaces the Strong Collection argument can be iterated at a point.

\begin{lemma}\label{rrs}
Suppose the following construction is possible for every definable serial relation on a definable class $X$. On a basic open $W_0$ forcing seriality and $a_0\subseteq X$, fix $t\in W_0$. Suppose we can choose names $a_n$ and decreasing neighbourhoods $W_n$ of $t$ so that
\begin{equation*}
 W_{n+1}\Vdash a_{n+1}\subseteq X\ \land\
       (\forall x\in a_n)(\exists y\in a_{n+1})\,xRy,
 \qquad t\in\operatorname{int}\bigcap_{n<\omega}W_n .
\end{equation*}
Then the interpretation validates $\RRS$.
\end{lemma}
\begin{proof}
Take the union of the entry lists of the $a_n$, keeping the original weights. This is a name $b$ by regularity of $\kappa$. On the common neighbourhood each of its active entries comes from some $a_n$, and so has a successor locally among the entries from $a_{n+1}$. By~\eqref{bounded} this forces seriality on $b$ and $a_0\subseteq b\subseteq X$. Such neighbourhoods cover $W_0$.
\end{proof}

\section{The space of labelled trees}\label{sec:points}

We construct the first interpretation, denoted by $\Tr$. A label at a vertex is a nonempty set of bits. At a point, a single bit can be transmitted simultaneously to a large family of vertices. In specifying a neighbourhood we can require only finitely many transmissions from any one vertex. This difference will allow simultaneous refinement while leaving enough freedom to defeat a proposed generating set.

For $\alpha<\kappa$ choose increasing regular cardinals $\theta_\alpha<\kappa$ by recursion, with
\begin{equation}\label{growth}
 m_\alpha=\aleph_0+|\alpha|+\sum_{\xi<\alpha}\theta_\xi,
       \qquad \theta_\alpha>2^{m_\alpha}.
\end{equation}
We take the successor of the indicated power. These widths are cofinal in $\kappa$.

\subsection{The tree coordinates}

At layer $\alpha$ put $D_\alpha=\theta_\alpha^{<\omega}$.
The coordinate $J_\alpha$ is a prefix-closed subtree of $D_\alpha$. It contains the empty word $o$, and every node has $\theta_\alpha$ immediate successors.
A basic requirement $F_\alpha\subseteq J_\alpha$ specifies a prefix-closed tree containing $o$, of size $<\theta_\alpha$, with no infinite branch. An omitted requirement means $F_\alpha=\{o\}$. A finite union of requirements is such a requirement, since one summand would contain prefixes of unbounded length along any alleged infinite branch.

\subsection{Vertices, labels and arrows}

For each $\alpha$, each depth $n\ge 1$ and each rank $r\in\omega$ there is a disjoint set $V_{\alpha n r}$ of $\theta_\alpha$ vertices. Identify $V_{\alpha n0}$ with the nodes of length $n$ of $D_\alpha$, tagged by $\alpha$. Write $V_\alpha$ for the union over $n,r$. At each vertex $v$ there is a label $\varnothing\ne L(v)\subseteq\{0,1\}$. An arrow
\begin{equation*}
            u\longrightarrow v,\quad
   u\in V_{\alpha n s},\quad v\in V_{\beta n r}
\end{equation*}
is allowed only when $\alpha<\beta$ and $s>r$.
A point selects a transitive set of allowed arrows with
\begin{equation}\label{prop}
                 u\longrightarrow v\ \implies\ L(u)\subseteq L(v).
\end{equation}
In addition we impose the following requirement on points.
\begin{description}
\item[Common sources.] For every $\alpha<\beta$ and every type $(n,r)$ there exist $s>r$ and a set $C\subseteq V_{\alpha n s}$ of size $\theta_\alpha$ such that
\begin{equation*}
              (\forall u\in C)(\forall v\in V_{\beta n r})
                       \quad u\longrightarrow v .
\end{equation*}
\end{description}
The set $C$ and rank $s$ may depend on the point and on the four indices. No particular choice of $C$ is part of the point.
The possibility of increasing $s$ when composing two such families is important.

Let $T$ be the space of these data, including the independent tree coordinates. It has a greatest point, with full trees, both bits at every vertex and every allowed arrow.

\subsection{The topology}

A chart $W$ specifies three sorts of positive data.
\begin{enumerate}
\item Finitely many requirements $b\in L(v)$, called pins.
\item A small set $E_W$ of required allowed arrows. Each vertex has finite outdegree in $E_W$, and for each $\alpha$
\begin{equation*}
          |\src(E_W)\cap V_\alpha|<\theta_\alpha .
\end{equation*}
\item Tree requirements $F_\alpha$ as above at a small set of layers.
\end{enumerate}
The outdegree condition refers to the list of requirements.
Points generally have very large outdegrees. The chart denotes all points meeting the requirements. Charts form a basis because finite unions of each of the three lists are admissible. The set of all layers mentioned by one chart is bounded in $\kappa$.

Two elementary estimates will be used repeatedly.
\begin{enumerate}
\item At layer $\alpha$, fewer than $\theta_\alpha$ vertices are incident with $E_W$. For targets, count the finitely many arrows from each of the at most $m_\alpha$ lower vertices.
\item The forward closure of a finite set of vertices in $E_W$ is finite. Along each path the natural number rank strictly decreases, and there are only finitely many next steps.
\end{enumerate}

Let $T_{<k}$ and $T_{\le k}$ be the corresponding spaces on initial segments, with the same kinds of charts. Write $\pi_{<k}$ and $\pi_{\le k}$ for the projections. We shall also use the space $P_k$ retaining everything below $k$, and the vertices, labels and incoming arrows of layer $k$, \emph{omitting $J_k$}.
Write $p_k:T\to P_k$ for this projection and $q_k:P_k\to T_{<k}$ for the further restriction. A superscript $p$ on a chart denotes the chart obtained by retaining the requirements visible in $P_k$.

\begin{lemma}\label{proj}
These projections are continuous open surjections. In particular $p_k(W)=W^p$. All the initial segment spaces and their topologies are small.
\end{lemma}
\begin{proof}
Any point of the retained chart extends by giving both bits to all later vertices, adding every allowed arrow whose target is later, and using full trees at all omitted coordinates. This gives an extension in $W$, since there are no downward arrows in layer order. Inverse images of charts are charts. Smallness follows from~\eqref{growth} and inaccessibility.
\end{proof}

All these spaces are ordered by inclusion of the positive data.
All opens are upward closed. In particular, if $z$ lies below $x$ and a chart contains $z$, it contains $x$.

\section{Simultaneous refinement on the tree space}\label{sec:cover}

We use a level $k>0$ to separate the names already given from witnesses that may depend on any later layers. Retaining incoming arrows at level $k$ lets us route a request through a new source. Omitting the tree $J_k$ lets us do this for fewer than $\theta_k$ tests.

\begin{lemma}\label{refine}
Fix $0<k<\kappa$ and $|I|<\theta_k$. For each $i\in I$ let $A_i$ be a chart of $P_k$. Suppose that $t\in W$ for a chart $W$ of $T$ and that the opens $U_{ih}$ cover $W\cap p_k^{-1}A_i$ for each $i$. There exist a chart $V$ with $t\in V\subseteq W$ and fewer than $\theta_k$ triples $(i,h,Q)$ with $Q$ a chart of $P_k$ such that
\begin{align}
 Q&\subseteq W^p\cap A_i,\qquad V\cap p_k^{-1}Q\subseteq U_{ih},\label{inside}\\
 W^p\cap A_i&\subseteq
   \bigcup\{Q:(i,h,Q)\text{ is listed for some }h\}.\label{total}
\end{align}
The only requirements added to $W$ in forming $V$ are arrows with sources in layers $\ge k$ and tree tests at layers $\ge k$.
\end{lemma}

\begin{proof}
The point $t$ has to satisfy every new requirement in $V$, but its projection need not belong to $A_i$. We shall work with two different points. A point $z$ of the projected chart fixes the information to be recorded in $Q$. A lift $y$ of $z$ will let us choose a member of the cover. Only certain arrows and tree tests from this lift will be required at $t$.

\emph{Reduction to a small set of points.}
Fix a row $i$ and write $C_i=W^p\cap A_i$, using the union of the two requirement lists. For each $x\in C_i$ form a smaller point $z\le x$ of $P_k$.
Keep the entire restriction below $k$. For each source layer $\alpha<k$ and type $(n,r)$ at $k$, select one common family of sources in $x$ into $V_{knr}$. Retain their arrows to that entire target type and all required arrows of $C_i$. Together with the fixed arrows below $k$ take transitive closure. At a vertex of layer $k$ retain just its pins from $C_i$ and all bits transmitted along retained incoming arrows. These labels are nonempty since $k>0$. They lie inside the corresponding labels of $x$. This defines a point of $C_i$.

There are at most $2^{m_k}$ possible such $z$ for fixed $i$.
The data below $k$ have that bound. The families chosen above are coded by subsets of the lower vertices indexed by $(\alpha,n,r)$, together with the source ranks. Their total code also has size at most $m_k$. All other data are determined by this code and the fixed chart. In particular we never enumerate arbitrary label assignments on $V_k$, or arbitrary $J_k$.
Let $Z_i$ consist of all reductions so obtained. No simultaneous choice of a reduction for every $x$ is needed. We will use the following property.
\begin{equation}\label{uniform}
\begin{gathered}
u\text{ below }k,\quad u\to w\text{ in }z,\quad
 w\in V_{kns}\setminus\tgt(E_{C_i})\\
 {}\Longrightarrow\quad
             u\to w'\text{ in }z\quad\text{for every }w'\in V_{kns}.
\end{gathered}
\end{equation}
Indeed the last generating arrow of a path to $w$ is a selected common arrow.

The set of pairs $(i,z)$ has size at most $|I|\cdot 2^{m_k}<\theta_k$. Well-order it in order type $\mu<\theta_k$. At step $\xi<\mu$ corresponding to $(i,z)$ we will find $h$, a chart $Q$ and a chart $R_\xi$ of extra requirements such that
\begin{equation}\label{stepchart}
  z\in Q\subseteq C_i,\qquad t\in R_\xi,\qquad
  W\cap R_\xi\cap p_k^{-1}Q\subseteq U_{ih}.
\end{equation}
If the extra requirements can be combined, this suffices. Indeed every $x\in C_i$ lies above some $z\in Z_i$ and hence belongs to its upward closed $Q$.

\emph{A test point for one pair.}
We add arrows only from layers at or above $k$, and tree tests only at such layers. Maintain the following conditions on the earlier steps. The added requirements all hold at $t$, and no pins have been added. Extra arrow lists from different steps have disjoint sources. Each list has finite outdegree and fewer than $\theta_\alpha$ sources at each layer $\alpha$. At each layer the added tree tests use disjoint sets of first exits from the original tree test of $W$, as specified below. These conditions hold initially with empty lists.

At each $\alpha\ge k$ forbid as new sources all vertices incident with $E_W$ and all sources of additional arrows retained at earlier steps. At layer $k$ also forbid the targets of all the $E_{A_j}$, $j\in I$. Each $A_j$ contributes at most $m_k$ such targets, since its arrows start below $k$ and have finite outdegree. Call the resulting set $B_\alpha$. By regularity and the incidence estimate it has size $<\theta_\alpha$. More explicitly, at step $\xi$ the previous source lists contribute a union of $|\xi|<\theta_k\le\theta_\alpha$ sets of size $<\theta_\alpha$. The further contribution at $k$ is at most $|I|\cdot m_k<\theta_k$. The same bounds hold at limit steps.

For $\beta>\alpha\ge k$ and target type $(n,r)$ let
\begin{equation*}
 C_s=\{u\in V_{\alpha n s}:(\forall v\in V_{\beta n r})\
                          u\to v\text{ in }t\}.
\end{equation*}
Choose the least $s>r$ for which $|C_s|=\theta_\alpha$. Include all arrows from $C_s\setminus B_\alpha$ to $V_{\beta n r}$ in a list $D$, taking the union over these indices. Each remaining family still has size $\theta_\alpha$.
Every arrow out of layer $k$ in $D$ thus has $\theta_k$ interchangeable sources of its own type. The list $D$ is used only to construct a point. It need not satisfy either size condition on a chart.

The points $t$ and $z$ need not agree below the cut. We borrow arrows from $t$ and recompute the labels above the cut. Form $y$ by retaining $z$ on $P_k$ and taking the transitive closure of the arrows of $z$, $E_W$ and $D$. Above $k$ use the least labels containing the required pins and the bits transmitted from $z$ and from these pins along the generating arrows. Explicitly, a bit is present if it starts at a vertex of $z$ or a pin and travels along a finite path, possibly empty. Every vertex above $k$ receives a bit from layer $k$. The common-source requirement from a layer $\alpha<k$ into a type above $k$ holds by composition. Take a family from layer $k$ to that type, then a family from $\alpha$ to the entire source type at $k$. All other pairs of layers are covered directly. The retained data on $P_k$ have not changed.

For $\alpha\ge k$ put $F_\alpha=F_\alpha(W)$ and call the shortest prefix outside $F_\alpha$ of a node outside $F_\alpha$ its \emph{exit}. From $J_\alpha(t)$ delete all exits used at this layer in earlier steps and their descendants. This deletes fewer than $\theta_\alpha$ exits, leaving $\theta_\alpha$ children at each retained node, and preserves $F_\alpha$. Use the result for $J_\alpha(y)$. Below $k$ the trees were already fixed in $z$.
Thus $y\in W\cap p_k^{-1}A_i$. Earlier charts $R_\zeta$ need not contain $y$. Their role here is only to exclude sources and exits. Choose $h$ and a chart $H$ through $y$ contained in $W\cap U_{ih}\cap p_k^{-1}A_i$.

\emph{Recording the witness.}
Start $Q$ with the three lists $W^p,H^p,A_i$, all satisfied by $z$.
For each $\alpha\ge k$ record the tree test of $H$ at that layer as an extra requirement at $t$. Mark as used the exits of all its nodes outside $F_\alpha$. By construction none of these exits was used earlier.

We detail how to enforce the arrow list of $H$. A path in the generating graph of $y$ can use arrows of $z$ only before it has passed above $k$. Once it uses a required arrow of $W$ ending above $k$, any further generating arrows must be in $E_W$, because no target of $E_W$ is a source in $D$. At layer $k$ the targets of both $E_W$ and $E_{A_i}$ are excluded. This exclusion concerns the fixed lists in $C_i$. The requests in $H$ were chosen later. Indeed a source below $k$ could have just one required edge into a given type at $k$, with all the common sources chosen elsewhere. At that exceptional target the conclusion of~\eqref{uniform} could fail.

\emph{Sources at or above $k$.}
An arrow of $H$ starting there is either implied by $E_W$ alone, or it can be witnessed by a path starting with an arrow of $D$.
In the second case the entire path is in $t$ by construction, so record the \emph{single requested arrow} at $t$. Its source is outside $B_\alpha$. This list is a sublist of $E_H$ and therefore has finite outdegree and the requisite bound at each layer.
We do not record all intermediate edges of such paths.

\emph{Sources below $k$.}
Those arrows ending at or below $k$ are already in $H^p$.
For a requested arrow $u\to v$ ending above $k$, follow a generating path up to its first crossing beyond $k$.
If the crossing is an arrow $a\to b$ of $E_W$, the suffix uses only $E_W$. Require $u\to a$ in $Q$ if $u\ne a$. This shortcut belongs to $z$.

Otherwise the crossing is $w\to b$ in $D$ with $w$ in layer $k$.
Then $u\to w$ in $z$, and $w$ is not a target of $E_{C_i}$. By~\eqref{uniform}, $u$ reaches the whole type of $w$ in $z$.
The selected common family for this crossing gives $\theta_k$ possible replacements $w'$ of that same type with $w'\to b$ in $D$. Choose the replacements successively without repetition. There are at most $m_k$ requests from sources below $k$ by finite outdegree in $E_H$. Even if all candidate families overlap, fewer than $\theta_k$ choices have been used at any step. The ranks satisfy
\begin{equation*}
 \operatorname{rk}(u)>\operatorname{rk}(w')=\operatorname{rk}(w)>
                 \operatorname{rk}(b)\ge\operatorname{rk}(v).
\end{equation*} Require $u\to w'$ in $Q$ and record $w'\to v$ at $t$. The latter is valid by transitivity in $t$, since the remainder from $b$ to $v$ uses only arrows in $t$. All these extra sources avoid $B_k$.

For each lower vertex $u$ the number of added arrows in $Q$ so far is at most its outdegree in $E_H$. Their sources form a subset of $\src(E_H)$. Thus both bounds on the arrow list hold. The extra arrows at $k$ have distinct sources for this part of the construction, so they can be combined with the preceding sublist without losing finite outdegree.

\emph{Pins.}
For each of the finitely many pins of $H$ above $k$ choose a finite generating path that delivers this bit. Its start is a pin of $W$ or a bit of $z$. In the latter case put this bit in $Q$. Record the edges of $z$ along the path in $Q$, leave the edges of $E_W$ in place, and record the edges of $D$ as additional requirements at $t$. This costs only finitely many arrows and pins. Every additional source at $t$ is again outside the corresponding forbidden set. The pins of $H$ at or below $k$ were already in $Q$.

Every point satisfying $W$, these extra requirements, and $p_k^{-1}Q$ now satisfies the entire chart $H$, by transitivity and~\eqref{prop}. All requirements in $Q$ hold at $z$.
Take precisely the recorded arrows and tree tests at $t$ for $R_\xi$. They satisfy~\eqref{stepchart} and preserve the stated conditions on sources and exits.

\emph{Combining the steps.}
Form $V$ by adjoining the lists of all $R_\xi$ to the lists of $W$. Additional arrow sources at different steps are disjoint, so outdegree stays finite at each vertex. The number of sources at each layer $\alpha\ge k$ remains $<\theta_\alpha$ by regularity.
The entire list is small by regularity of $\kappa$. For each $\alpha\ge k$ take the union of $F_\alpha$ and the recorded tree tests. This union has size $<\theta_\alpha$. The size bound alone would not suffice. For instance, the finite initial paths along a fixed branch form countably many admissible tests whose union contains that branch. Here any infinite branch would have to leave $F_\alpha$. Its first exit belongs to only one step. By prefix closure every test containing a later node of the branch also contains that exit. The entire tail of the branch would therefore lie in a single well-founded test, which is impossible.

Consequently $V$ is a chart through $t$. Every additional arrow has target above $k$, the new tree tests begin at $J_k$, and no new pin is recorded.

Hence $p_k(V)=W^p$. Now~\eqref{inside} follows from~\eqref{stepchart} and~\eqref{total} from the reduction to $Z_i$.
\end{proof}

\begin{proposition}\label{treeplus}
The interpretation $\Tr$ validates $\CZF$, $\uREA$, strong multiple choice, $\RRS$ and weak excluded middle.
\end{proposition}
\begin{proof}
For a finite tuple of names choose $k>0$ above their hereditary supports so that $\theta_k$ exceeds their ranks and the total number of hereditary entries. Put
\begin{equation*}
  \lambda=\theta_k,\qquad \mathcal H=\{p_k^{-1}Q:Q\text{ a chart of }P_k\}.
\end{equation*}
These weights are supported on $T_{\le k}$. There are at most $2^{m_k}$ charts of $T_{<k}$, since their requirements are coded by subsets of a set of size at most $m_k$. Write each old coefficient as the union of the charts it contains on that segment, lifted to $P_k$ and then to $T$. Replace the corresponding entry by one copy on each such chart and perform the same replacement recursively on the subnames. The entry equations give equality everywhere by induction. Regularity and $2^{m_k}<\theta_k$ keep the resulting names in $D(\lambda,\mathcal H)$. Lemma~\ref{refine} gives Definition~\ref{criterion}, so Proposition~\ref{common} applies.

To apply Lemma~\ref{rrs}, suppose $W_n$ forces $a_n\subseteq X$ as well as seriality on $X$. Choose $k_n$ large enough for $a_n$ as above and strictly past every layer mentioned by $W_n$ and every previous cut. Split the weights of $a_n$ on the old segment. Apply Lemma~\ref{refine} with the witness opens for $y\in X\land xRy$ in the row indexed by the entry $x$. Take its chart $V$ as $W_{n+1}$ and use the name from the Strong Collection argument as $a_{n+1}$. The splitting changes no truth value and needs no shrinkage of $W_n$.

Combine the requirement lists of all the $W_n$. No new pin has been added. Each layer acquires new arrow sources and new tree tests in at most one round, since the next cut lies beyond every layer just used. Thus each local bound and the branch condition persist. The countable union of the lists is small, and the resulting chart contains $t$ and lies in every $W_n$.

Finally every nonempty open contains the greatest point and is therefore dense. For each truth value either its negation or its double negation is $T$.
\end{proof}

\section{The binary tree diagonal}\label{diag}

Write $S=2^{<\omega}$, with root $o$, and abbreviate closure under the two-child rules by $\mathrm{cl}$. The internal tree of finite binary words is represented by $\ch S$. Indeed the length of any word is locally a check natural number, and for a fixed finite length one can refine successively for the values of its finitely many bits. The resulting word is locally a check word. The same verification identifies the internal two-child rules with the check rules.

At layer $\gamma$ define a name $M_\gamma\subseteq\ch S$ by assigning to $\ch s$, $|s|=n$, the open weight
\begin{equation}\label{read}
 \{t:\exists v\in J_\gamma(t)\ (|v|=n\ \land\
            (\forall j=1,\ldots,n)\ s_j\in L_t(v|j))\}.
\end{equation}
Here $v|j$ is the prefix of length $j$, viewed as a rank zero vertex at layer $\gamma$. A finite path test and finitely many pins suffice for a witness, so this weight is supported and open.
The empty word has full weight. Every witness extends by a child of $v$ and a bit in its nonempty label. Thus $\mathrm{cl}(M_\gamma)$ holds everywhere. In fact these sets are also prefix-closed. For check words the membership truth is exactly~\eqref{read}, since distinct check words have empty equality truth.

Each $M_\gamma$ has no internal infinite branch. Indeed, suppose a chart forces a particular branch and choose $n\ge1$ above all depths of its pins. The prefix of length $n$ is locally a check word. Distinct such words have disjoint equality regions for this prefix, whereas all nonempty opens meet. Hence one word works on the whole chart. Give every vertex at depth $n$ only the bit opposite to the last bit of this word, with both bits elsewhere, all arrows and full trees. This point satisfies the chart and omits the word from $M_\gamma$.

A closed subset through the root may itself branch. To rule out an entire set of such subsets we must preserve the memberships of an old candidate while changing the new tree.

\begin{lemma}\label{exception}
Fix any chart data at one depth $n$ and a bit $b$. They can be realized at this depth so that only finitely many vertices carry $b$. This remains true if the realization is only needed on a bounded initial segment containing these data.
\end{lemma}
\begin{proof}
Let $E$ be the forward closure, under the required arrows, of the vertices at which the chart explicitly requires $b$. The rank and outdegree estimate makes $E$ finite. Give every vertex the bit $1-b$, and give the bit $b$ exactly at $E$.
Keep the required arrows, add all allowed arrows whose source is outside $E$, and take transitive closure. The labels respect the generating arrows by forward closure, hence all arrows.
For a target type of rank $r$ every earlier layer still has its full cardinality of sources at rank $r+1$ outside $E$.
\end{proof}

\begin{proposition}\label{neg}
No nonempty open forces $\Bin$. In fact there is no generating set even if one only asks to refine prefix-closed pruned subsets containing the root, through the root, by arbitrary pruned subsets.
\end{proposition}
\begin{proof}
Suppose some chart forces a particular name $G$ to be a set of pruned subsets satisfying even the restricted requirement. Choose $\gamma$ strictly above all layers in the hereditary support of $G$ and this chart. Apply generation to $M_\gamma$ at $o$. By the entry equation~\eqref{bounded}, after restriction to a nonempty chart $W$ there is a particular entry $g$ of $G$ with
\begin{equation}\label{g}
      W\Vdash\mathrm{cl}(g)\land\ch o\in g\land g\subseteq M_\gamma .
\end{equation}
The chart $W$ may now involve $\gamma$ and arbitrarily later layers. Write $F$ for its tree test at $\gamma$.
For each $s$ the truth $\vv{\ch s\in g}$ is pulled back from an open $O_s$ on $T_{<\gamma}$, since $g$ itself is an old entry.

Fix an initial segment ending strictly beyond $\gamma$ and all layers of $W$. Keep all trees in this segment full for the moment.
We construct an external infinite sequence $b_1,b_2,\ldots$.
At step $n$ the data of the vertices and arrows at depths $1,\ldots,n$ in the segment will be fixed permanently. We also keep the requirements of $W$ and a finite list of additional charts on $T_{<\gamma}$, one for each word already selected.
The charts certify membership in the corresponding $O_s$.
At depth zero the empty word needs no extra chart by~\eqref{g}.

Suppose $s=b_1\cdots b_{n-1}$ has been reached. Complete the data provisionally by using both bits and all allowed arrows at the unprocessed depths. Earlier depths already satisfy the requirements, and different depths have no arrows between them.
Extend past the segment by the greatest extension of Lemma~\ref{proj}. This point is in $W$ and in the membership open for $s$. By~\eqref{g} some child $s\app b_n$ has membership there. Retain a chart on $T_{<\gamma}$ about the restriction of this point inside $O_{s\app b_n}$. The new chart agrees with the already fixed depths and the full old trees. At depth $n$ apply Lemma~\ref{exception} on the segment to the combined finite list of charts, with bit $b_n$. Freeze this realization and proceed.

After all steps combine the frozen data on the fixed segment and extend by the greatest extension. We are constructing a point. The combined requirement lists of the membership charts need not define a chart. Each chosen membership is preserved, since every requirement of every retained chart is satisfied at its own depth or on a fixed old tree. In particular the sets
\begin{equation*}
 H_n=\{v\in D_\gamma: |v|=n,\quad
            b_j\in L(v|j)\text{ for all }1\le j\le n\}
                  \qquad(n\ge 1)
\end{equation*}
are finite because the bit $b_n$ occurs at only finitely many vertices of the relevant depth in the segment.

Finally change only $J_\gamma$. Delete from its full tree all nodes in $\bigcup_{n\ge1}(H_n\setminus F)$ and their descendants.
This preserves $F$ by prefix closure. Every retained node loses only finitely many immediate children, so the new tree is allowed.
It still gives a point of $W$. All the selected words still belong to $g$ there because their opens are supported strictly below $\gamma$. By~\eqref{g} and~\eqref{read}, $F\cap H_n$ is nonempty at every level. These levels, with the root, form a prefix-closed finitely branching tree. External K\H{o}nig's lemma gives an infinite branch of $F$, a contradiction.
\end{proof}

The infinite sequence and K\H{o}nig's lemma occur only in the classical metatheory. No internal choice of a branch was used.

The only test used against $G$ was $M_\gamma$, a prefix-closed set through the root. We used no prefix condition on $g$. Thus even the restricted generation statement has empty truth value, and $\vv{\neg\Bin}=T$.

\section{The space of marked subsets}\label{tower}

The second interpretation, denoted by $\Mk$, uses a different space $T$. Its projections have enough points below a neighbourhood to transport single witnesses. For two inputs we will need to distinguish a common upper bound anywhere in a fibre from one inside the subspace used for the projection.

\subsection{Local sections and their obstruction}
For $n\ge1$ let $P_n$ be the poset of nonempty subsets of $[n+1]=\{1,\ldots,n+1\}$ under inclusion. A point of $E_n$ is a subset with a mark and a level,
\begin{equation*}
 E_n=\{(i,A,a):1\le i\le n,\ A\in P_n,\ a\in A\},
        \qquad p_n(i,A,a)=A .
\end{equation*}
The order is given by
\begin{equation}\label{eq:order}
 (i,A,a)\le(j,B,b)\quad\Longleftrightarrow\quad
 A\subseteq B\ \land\
   \bigl(i<j\ \lor\ (i=j\land a=b)\bigr).
\end{equation}
Thus an increase of level permits a change of mark. At a fixed level the mark must persist. Transitivity and antisymmetry follow immediately. Use the upper-set topology on each poset. The maps $p_n$ are continuous open surjections. Indeed, the image of $\dir(i,A,a)$ is $\dir A$.

\pagebreak[3]
\begin{lemma}\label{nosection}
There is no monotone section $P_n\to E_n$ of $p_n$.
\end{lemma}
\begin{proof}
Suppose $s(A)=(i(A),A,a(A))$. Start with $A_0=[n+1]$ and set
\begin{equation*}
                 A_{j+1}=A_j\setminus\{a(A_j)\},
                          \qquad 0\le j<n .
\end{equation*}
All $n+1$ sets are nonempty. Since the mark of $A_j$ is absent from $A_{j+1}$, monotonicity and~\eqref{eq:order} imply $i(A_{j+1})<i(A_j)$. This requires $n+1$ distinct levels among just $n$.
\end{proof}

Over $\dir A$ there is, however, a section into $\dir(i,A,a)$ given by $B\mapsto(i,B,a)$. It is monotone, and its value is the least point of this upper set in the specified fibre. The availability of these local sections will be used below.

Call all lifts of singletons viable. A lift of a larger set $A$ is viable if it has a viable lift below it over each nonempty immediate predecessor of $A$. Then
\begin{equation}\label{viable}
      (i,A,a)\ \text{is viable}\quad\Longleftrightarrow\quad i\ge |A|.
\end{equation}
Indeed, for $|A|>1$, deleting $a$ requires a strictly lower level, which by induction is at least $|A|-1$. Conversely, at level $i\ge |A|$ any mark at level $i-1$ works over each immediate predecessor. This criterion detects the obstruction at the top without searching through possible sections.

\subsection{Columns and fresh coordinates}\label{space}
Let $X$ be the disjoint union of the $P_n$ with one extra point $\infty$. Each $P_n$ is open with its given topology, and a neighbourhood basis at $\infty$ is
\begin{equation*}
          X_N=\{\infty\}\cup\bigcup_{n\ge N}P_n .
\end{equation*}
Let $Y$ be the disjoint union of the $E_n$ and a fibre of points $e_t$ for $t\in\mathbb Q\cap(0,1]$ over $\infty$.
The $E_n$ are open with their upper-set topology. At $e_t$ use the basic neighbourhoods
\begin{equation*}
    H(r,N)=\{e_s:s>r\}\ \cup\
    \bigcup_{n\ge N}\{(i,A,a)\in E_n:i/n>r\},
             \qquad 0\le r<t,\quad r\in\mathbb Q .
\end{equation*}
The displayed families form a basis by finite intersection. Projection $p:Y\to X$ uses $p_n$ and sends $e_t$ to $\infty$. It is continuous and open, since $pH(r,N)=X_N$ and the $p_n$ are open.

Adjoin one point $\bot_x$ over each $x\in X$, obtaining $\bar p:\bar Y\to X$. Take as a basis the opens of $Y$ and the sets $\bar p^{-1}O$ for $O$ open in $X$. In particular $Y$ is open.
The projection is still continuous and open. The map $x\mapsto\bot_x$ is a continuous section. In the specialization order, with $a\le b$ meaning every open through $a$ contains $b$, the point $\bot_x$ lies below every point of its fibre.

Use columns $d\in\N$ and coordinates $\gamma<\kappa$ within each column.
Write $C=\N\times\kappa$. For $D\subseteq C$ put
\begin{equation*}
 T_D=\{(x,y)\in X^{\N}\times\bar Y^D:
                 \bar p(y_{d,\gamma})=x_d\text{ for }(d,\gamma)\in D\}.
\end{equation*}
Use the subspace topology of the product. Even $T_{\varnothing}$ keeps all base coordinates. Put $T=T_C$ and write $\pi_D:T\to T_D$.
Restrictions between these spaces are open continuous surjections.
Indeed a finite box projects by keeping the specified old conditions and replacing each omitted coordinate condition by its open image in the corresponding base column. The choices on different omitted coordinates are independent once their bases are fixed. Filling omitted coordinates by their bottom points gives a continuous section $b_D$ of $\pi_D$, and
\begin{equation}\label{eq:bottom}
                     b_D\pi_D(t)\le t \qquad(t\in T).
\end{equation}

Call an open supported if it has the form $\pi_D^{-1}O$ with $|D|<\kappa$. Every basic finite box is supported. For such $D$, both $T_D$ and $\OO(T_D)$ have cardinality $<\kappa$. This follows from the strong limit property and the sizes of the spaces above.

Every open cover of a supported open $\pi_D^{-1}O$ has a small subcover. Choose one member containing $b_D(u)$ for each $u\in O$. By~\eqref{eq:bottom} it covers the whole fibre over $u$. The same argument works after refinement by basic boxes. This proves the hypothesis of Lemma~\ref{rrs} with a constant neighbourhood. Fix a basic box $W$ forcing the hypotheses at the initial step. For an entry $(x,\sigma)$ of the current name, the open $W\cap\sigma$ is supported. Refine the witness opens for $y\in X\land xRy$ there by basic boxes contained in $W\cap\sigma$ and take a small subcover. Give the corresponding witnesses these boxes as weights. Combining all the rows still gives a small name and proves the next step on $W$ itself.

\subsection{Open projections from below}

A witness required to lie in a prescribed box need not be available at the bottom point of its fibre. The next construction replaces that single point by a subspace of lower points inside the box.

\begin{lemma}[Open projection from below]\label{low}
Fix $D\subseteq C$, $t\in W$ with $W$ open in $T$.
There exist an open neighbourhood $V$ of $t$ in $W$, an open $O\subseteq T_D$, and a subspace $L\subseteq W$ with
\begin{equation*}
   \pi_D V=O,\qquad \pi_D|_L:L\longrightarrow O
                \text{ an open surjection},\qquad
   \ell\le v\text{ if }\ell\in L,\ v\in V,\ \pi_D\ell=\pi_Dv .
\end{equation*}
We may take $|L|\le |T_D|\cdot\aleph_0$. The subspace $L$ need not be open in $T$.
\end{lemma}
\begin{proof}
Shrink $W$ to a basic box through $t$. Absorb the conditions on $D$ and on base columns in an open of $T_D$. At every fresh coordinate where $t$ is bottom, a neighbourhood condition can also be absorbed in the base by shrinking to $\bar p^{-1}U$. On fresh coordinates without remaining conditions use the bottom section for $L$ and allow all values for $V$. Only finitely many fresh active coordinates remain.

At such a coordinate in $E_n$ shrink the condition to the principal upper set through the given point. Use that upper set for $V$ and the least section of Section~\ref{tower} for $L$, restricting the base to the image. The projection of this section is an open bijection onto its base.

At such a coordinate over $\infty$, shrink the condition to $H(r,N)$ with $t$ having value $e_s$ there. Choose a rational $r<b<s$ and $N'\ge N$ so large that for all $n\ge N'$ an integer $i$ satisfies $r<i/n<b$. Restrict the base to $X_{N'}$.
Use $H(b,N')$ for $V$. For $L$ allow precisely
\begin{equation}\label{eq:strip}
 \{e_a:r<a<b\}\ \cup\
       \bigcup_{n\ge N'}\{(i,A,a)\in E_n:r<i/n<b\}.
\end{equation}
Every allowed lower value is below every allowed upper value in the same fibre. The lower subspace projects openly onto $X_{N'}$.
Inside an $E_n$ this follows by keeping the level and mark fixed.
At $e_a$ a basic neighbourhood has threshold $q<a$. For all sufficiently large $n$ there is an $i$ with $\max(q,r)<i/n<b$, so the image of the relative neighbourhood contains every such $P_n$ and $\infty$.

Intersect the finitely many indicated old conditions to give $O$.
All hold at $\pi_Dt$. Form $V$ and $L$ simultaneously over $O$ from these prescriptions. For a basic box intersected with $L$, its projection is given by the old conditions and the open images in each base column of the restricted coordinate subspaces. At the other fresh coordinates one uses inverse image along the continuous bottom section. This proves openness, even when several constraints occur in the same column. Surjectivity follows by the separate nonempty fibre descriptions. The coordinatewise specialization inequality implies the asserted inequality on the product subspace. Over any old point only finitely many new coordinates can vary in $L$, each in a countable space. This gives the cardinal bound.
\end{proof}

\begin{proposition}\label{markplus}
The interpretation $\Mk$ validates $\CZF$, $\uREA$, strong multiple choice and $\RRS$.
\end{proposition}
\begin{proof}
Choose a common small support $D$ for the given names and an uncountable regular $\lambda<\kappa$ larger than $|T_D|$, their ranks and their hereditary numbers of entries. Put $\mathcal H=\{\pi_D^{-1}A:A\in\OO(T_D)\}$. The names already lie in $D(\lambda,\mathcal H)$.

Given row covers as in Definition~\ref{criterion}, write $\sigma_i=\pi_D^{-1}A_i$. Use $V,L,O$ of Lemma~\ref{low}. For each $i$ and each $u\in O\cap A_i$, choose a point of $L$ over $u$ and a cover member $U_{ih}$ containing that point. List the triple with coefficient
\begin{equation*}
 Q=\pi_D^{-1}\pi_D(L\cap\sigma_i\cap U_{ih}).
\end{equation*}
The restricted projection is open, so $Q\in\mathcal H$. These fewer than $\lambda$ triples satisfy~\eqref{rows}. Each $v\in V\cap Q$ lies above a point of $L\cap\sigma_i\cap U_{ih}$ in the same fibre, giving~\eqref{patch}. Shrink $V$ to a basic neighbourhood of $t$ if needed. Both inclusions persist. Apply Proposition~\ref{common} and the subcover argument above.
\end{proof}

\section{Unary reflection and binary generation}\label{unary}

Given a set of parameters, we first use Proposition~\ref{markplus} to construct a union-closed regular set $U$ containing them. We will prove that this same $U$ works for every subset $X\subseteq U$, every serial relation on $X$ and every starting point in $X$.

Regularity and closure under unions alone do not suffice for this assertion about a particular $U$. Even classically, take $U$ to be the hereditarily finite sets. Finite collection makes $U$ regular and $U$ is closed under unions. Yet for $X=\omega\subseteq U$ and the successor relation, any serial subset containing zero must contain every natural number. It cannot belong to $U$.

\subsection{Reflection inside a regular set}

For $k=1,2$ say that a regular set $U$ satisfies \emph{$k$-ary reflection} if, whenever $X\subseteq U$, $x_0\in X$ and $R\subseteq X^k\times X$ is total, there is $Y\in U$ such that
\begin{equation*}
   x_0\in Y\subseteq X,\qquad
   (\forall \mathbf x\in Y^k)(\exists y\in Y)\ \mathbf x R y.
\end{equation*}
Write $\RRS_k\text{-}\uREA$ for the assertion that every set is contained in a union-closed regular set with this property. The requirement $Y\in U$ is essential. At $k=1$ the reflection clause is that of Aczel and Rathjen~\cite[Definitions~13.2.1 and~13.2.2]{AR}. We require closure under unions separately. For total relations from $X^2$ to $X$, Aczel, Ishihara, Nemoto and Sangu~\cite[Theorem~6.2]{AIN} derive the set-generation axiom SGA, equivalent to finitary NID over $\CZF$~\cite[Theorem~7.3]{B}. We adapt their regular-set arguments to generation through a specified point, following in particular the proof of~\cite[Theorem~13.2.3]{AR}.

\pagebreak[3]
\begin{lemma}\label{arity}
Over $\CZF$, $\RRS_k\text{-}\uREA$ implies $\NID_k$ for $k=1,2$.
\end{lemma}
\begin{proof}
Let $R$ be a system of rules on $S$. For each $\mathbf s\in S^k$ let $R_{\mathbf s}$ consist of the rules with premise the image of $\mathbf s$. Choose $U$ as above containing as elements $2$, $S$ and all the $R_{\mathbf s}$. Regularity puts in $U$ the range of any function from a member of $U$ to $U$, by applying~\eqref{both} to its graph. Thus $U$ is closed under pairing, including ordered pairing. For $D,E\in U$ it contains $D\times E$, by forming each row, the set of rows, and its union.

Given a closed $M$ and $x\in M$, put $X=\{D\in U:D\subseteq M\}$. For $D_1,\ldots,D_k\in X$ form
\begin{equation*}
      T=\bigcup\{R_{\mathbf s}:\mathbf s\in D_1\times\cdots\times D_k\}\in U.
\end{equation*}
Every rule in $T$ has an answer in $M\subseteq U$. Regularity applied to the relation between these rules and their answers in $M$ gives some $D'\in X$ meeting every conclusion in $T$. In particular the relation $\mathcal R$ defined by
\begin{equation*}
 (D_1,\ldots,D_k)\,\mathcal R\,D'
 \quad\Longleftrightarrow\quad
 (\forall s_1\in D_1)\cdots(\forall s_k\in D_k)
 (\forall (A,B)\in R_{\mathbf s})\,(\exists y\in D')\,y\in B
\end{equation*}
is total from $X^k$ to $X$. All quantifiers on the right are bounded, so $\mathcal R$ is a set. We have made no simultaneous selection of answers.

Apply $k$-ary reflection starting at $\{x\}\in X$. It gives $Y\in U$ with $\{x\}\in Y\subseteq X$ closed under this relation in the displayed sense. Then $g=\bigcup Y$ belongs to $U$ and $x\in g\subseteq M$. For a rule with premise contained in $g$, take a length-$k$ enumeration and, for each of its finitely many positions, a member of $Y$ containing that entry. The reflected relation gives a member of $Y$ meeting the conclusion. Thus $g$ is closed. The set $\{g\in U:\cl_{S,R}(g)\}$ exists by bounded Separation. We chose $U$ from $S$ and $R$ alone, so the same set of generators works for every $M$ and $x$.
\end{proof}

\begin{theorem}\label{positive}
The interpretation $\Mk$ validates $\RRS_1\text{-}\uREA$ and hence $\NID_1$.
\end{theorem}
\begin{proof}
Start with an arbitrary name $a$. Choose $D,\lambda,\mathcal H$ for $a$ as in Proposition~\ref{markplus} and form the name $U$ of~\eqref{pool}. Thus $a\in U$ and $a\subseteq U$ hold everywhere. Keep these choices fixed throughout the proof. Suppose a box $W$ forces $X\subseteq U$, $x_0\in X$ and seriality of $R$ on $X$. By a local restriction take $x_0$ to be an actual entry of $U$. Fix $t\in W$ and take $V,L,O$ from Lemma~\ref{low}.

Starting with $P_0=\{x_0\}$, enlarge $P_n$ to $P_{n+1}$ as follows. For each $y\in P_n$ and each $\ell\in L\cap\vv{y\in X}$, include one entry $z$ of $U$ for which
\begin{equation*}
                  \ell\in\vv{z\in X\land yRz}.
\end{equation*}
Such an entry exists by seriality, $L\subseteq W$ and~\eqref{bounded}. All choices here are external. Since $|L|<\lambda$, regularity gives $|P|<\lambda$ for $P=\bigcup_n P_n$. Form
\begin{equation*}
 Y=\{(y,Q_y):y\in P\},\qquad
 Q_y=\pi_D^{-1}\pi_D(L\cap\vv{y\in X}).
\end{equation*}
Openness of $\pi_D|_L$ puts $Q_y$ in $\mathcal H$. Since $|P|<\lambda$, the ranks of the $y\in P$ are bounded below $\lambda$, so $Y$ is an entry of $U$. The seed is active throughout $V$ because $L\subseteq W$ and $\pi_D L=\pi_D V$. For $v\in V\cap Q_y$ there is a lower $\ell\in L$ in the same fibre witnessing $y\in X$. Its chosen successor $z$ satisfies $v\in Q_z$. The truths of $y\in X$ and $yRz$ persist from $\ell$ to $v$ by specialization. This proves $Y\subseteq X$ and seriality on $Y$ throughout $V$. Apply Lemma~\ref{arity} internally.
\end{proof}

In $\Tr$, even unary reflection inside one $U$ containing the binary words as elements would give $\Bin$. Indeed, on any pruned subset apply reflection to the child relation starting at a specified word. The pruned subsets belonging to $U$ would generate. The construction of $\RRS$ in Proposition~\ref{treeplus} can move beyond any fixed layer at each new round.

\subsection{A constant binary system}\label{failure}

The proof of Theorem~\ref{positive} would need an extra step for a relation with two inputs. At a point $v$ two projected memberships can be witnessed at different lower points $\ell_1,\ell_2$. Both lie below $v$, but the required joint witness must be found in $L$ for its answer to acquire the projected weight.

This distinction already occurs in the strip~\eqref{eq:strip}. Choose a component $n\ge N'$ and let $i$ be the highest level allowed there. Over $A=\{1,2\}$ the points $(i,A,1)$ and $(i,A,2)$ have no common upper bound in the strip. Their principal upper sets restricted to the strip both project onto sets containing $A$, while their intersection is empty. In the whole fibre a higher level is available. We now turn the failure of joint lifting into a fixed system for which generation would give a monotone section of $p_n$.
All atoms in this subsection are constant names for distinct external symbols. We suppress checks. Use the set
\begin{equation*}
 S_*=\{s_d:d\in\N\}\ \sqcup\ \{c_{d,n}:d\in\N,\ n\ge1\}
 \ \sqcup\ \{a_{d,n,z}:d\in\N,\ n\ge1,\ z\in E_n\}.
\end{equation*}
Take $R_*$ to be the constant name of the following set of rules.
For each $d,n$ include the rule
\begin{equation}\label{eq:lift}
   \{s_d\}\ \Longrightarrow\
       \{c_{d,n}\}\cup\{a_{d,n,z}:z\in E_n\}.
\end{equation}
For each $d,n$ and $z,z'\in E_n$ include
\begin{equation}\label{eq:joint}
  \{a_{d,n,z},a_{d,n,z'}\}\ \Longrightarrow\
                 \{a_{d,n,w}: w\ge z,\ w\ge z'\}.
\end{equation}
A singleton input is the image of a repeated pair. Both families are countable and all conclusions are finite, possibly empty.
For each rule, closure on $W$ means that the intersection of $W$ with all input membership opens lies in the union of the output membership opens, by~\eqref{bounded} and finiteness. The symbol $c_{d,n}$ will serve as an answer away from the component $P_n$.
No rule has a varying coefficient.

\begin{lemma}\label{generic}
For each $d,\gamma$ there is a closed name $M_{d,\gamma}$ having $s_d$ with weight $\{t:y_{d,\gamma}(t)\in Y\}$,
$c_{d,n}$ with weight $\{t:x_d(t)\notin P_n\}$, and $a_{d,n,z}$ with weight
\begin{equation*}
            \{t:y_{d,\gamma}(t)\in E_n,\quad
                            z\le y_{d,\gamma}(t)\}.
\end{equation*}
All other atoms are absent.
\end{lemma}
\begin{proof}
These are supported opens, since $P_n$ is clopen in $X$. When~\eqref{eq:lift} fires, either the base is outside $P_n$, giving $c_{d,n}$, or the active coordinate lies in $E_n$ and itself supplies a conclusion.
If~\eqref{eq:joint} fires, the coordinate itself is a common upper bound and supplies the answer. Rules in all other columns have no enabled input.
\end{proof}

\begin{theorem}\label{negative}
For the indicated names,
$\vv{\exists G\,\sg_{S_*,R_*}(G)}=\varnothing$.
\end{theorem}
\begin{proof}
Suppose that a nonempty open forces the existential. Pass to a nonempty basic box $W$ and one witness name $G$ on it. Choose a column $d$ not mentioned in the finitely many base and coordinate conditions of $W$. Choose a small hereditary support $D$ for $G$, and $\gamma$ with $(d,\gamma)\notin D$. The two choices serve different purposes. The column makes room for an apex point. The fresh coordinate guarantees independence of each entry of $G$ from that one coordinate.

Fix a point in $W$ and keep all its columns except $d$ fixed for the rest of the proof. In column $d$ set the base to $\infty$, the fresh coordinate to $e_1$, and all its other coordinates to $\bot_\infty$. Call the resulting point $t_0\in W$. The seed $s_d$ belongs to $M=M_{d,\gamma}$ there. By~\eqref{eq:gen},
Lemma~\ref{generic} and the bounded existential formula, a single entry $(g,U)$ of $G$ and a basic neighbourhood $V$ of $t_0$ satisfy
\begin{equation}\label{eq:witness}
 V\subseteq W\cap U,\qquad
 V\Vdash \cl_{S_*,R_*}(g)\land s_d\in g\land g\subseteq M .
\end{equation}
In particular one actual entry works throughout $V$. The open where the witness works may depend on the fresh coordinate.

For every sufficiently large $n$ and \emph{every} $x\in P_n$, the box $V$ contains the points with the fixed other columns, base $x$ in column $d$, bottom in its other coordinates and any level-$n$ point of $E_n$ over $x$ at the fresh coordinate. Indeed all bottom conditions and base conditions through $t_0$ contain an entire tail of base components. The remaining condition contains a set $H(r,N)$ with $r<1$, and $n/n=1$. There are only finitely many conditions to check. Fix one such $n$.

Let $\beta:P_n\to T$ keep the same other columns and put \emph{all} coordinates of column $d$ at bottom over $x$. This map is continuous by continuity of the bottom section. Define
\begin{equation*}
        F_x=\{z\in E_n:\beta(x)\in\vv{a_{d,n,z}\in g}\}.
\end{equation*}
The displayed truth values are pulled back from $T_D$. They have the same values at $\beta(x)$ and at every level-$n$ modification just described. We need no assertion that $\beta(x)\in V$.
We also need no continuous choice of these modifications.

For each $x$ take any one of these modifications. At this point in $V$, membership in $F_x$ is exactly membership of the corresponding atom in $g$. Apply~\eqref{eq:witness}.
\begin{enumerate}
\item Rule~\eqref{eq:lift} makes $F_x$ inhabited, since $c_{d,n}$ is absent from $M$ at this point.
\item Containment in $M$ implies $p_n(z)\le x$ for every $z\in F_x$.
\item Rule~\eqref{eq:joint} implies that every pair in $F_x$ has a common upper bound in $F_x$.
\end{enumerate}
This argument takes place in the classical metatheory. Enumerate the nonempty finite set $F_x$ and successively take upper bounds within it. The result is its unique greatest element $s(x)$, with $\varnothing\ne p_n(s(x))\subseteq x$.
For each $z$, the set $\{x:z\in F_x\}$ is open in $P_n$ by continuity of $\beta$. Thus $x\le x'$ implies $F_x\subseteq F_{x'}$, and hence $s(x)\le s(x')$. At a singleton we necessarily have $p_n(s(\{a\}))=\{a\}$. For every $a\in x$ monotonicity gives
\begin{equation*}
                  \{a\}=p_n(s(\{a\}))\subseteq p_n(s(x)).
\end{equation*}
Thus $p_n(s(x))=x$ for all $x$, contradicting Lemma~\ref{nosection}.
\end{proof}

The countably many independent columns ensure that the contradiction starts on \emph{any} inhabited open. Thus the construction gives internal negation. A failure at just one apex would only establish non-validity.

Together with Theorem~\ref{positive} and Lemma~\ref{arity}, Theorem~\ref{negative} also gives
\begin{equation*}
   \Mk\models(\RRS_1\text{-}\uREA)\ \land\ \neg(\RRS_2\text{-}\uREA).
\end{equation*}

There are $n(n+1)2^n$ points in $E_n$. Two points have no common upper bound exactly when both have level $n$ and their marks differ. In all other cases the union of the underlying sets admits a common lift, keeping the higher mark if the levels differ and raising the level if the levels agree but the marks differ. There are therefore $\binom{n+1}{2}4^n$ unordered pairs without an upper bound. Each mark occurs on $2^n$ subsets at the top level.

\subsection{A bound on rule incidences}

\begin{corollary}\label{localfin}
In $\Mk$ generation also fails for a constant countable system with computable presentations of its atoms and rules, one or two inputs, exactly two distinct outputs per rule, and at most three incidences per atom.
\end{corollary}
\begin{proof}
Count one incidence for each occurrence of an atom in a premise set or a conclusion set. Repeating a position in an enumeration of a singleton contributes no extra incidence. We describe transformations of the external system. Their generation implications hold internally by elementary set constructions in $\CZF$. All finite enumerations, including ordered lists of distinct outputs, are fixed by the explicit codes of our system.

For each rule $A\Rightarrow\{b_1,\ldots,b_m\}$ with $m>2$ introduce private symbols $h_2,\ldots,h_{m-1}$, and replace the rule by
\begin{equation*}
 A\Rightarrow\{b_1,h_2\},\qquad
 \{h_i\}\Rightarrow\{b_i,h_{i+1}\}\ (2\le i<m-1),\qquad
 \{h_{m-1}\}\Rightarrow\{b_{m-1},b_m\}.
\end{equation*}
Every new model projects to an old one by restriction, using finite induction along the list. An old model lifts by including $h_i$ exactly when it meets the suffix beginning at $b_i$.
Restriction after lifting is the identity. A generating family therefore projects to one for the original system, by applying generation to the lift through an original atom.

Next replace every atom by private copies $A_i,C_i,B_i$ for $i\in\N$. Use the following unary implications as links.
\begin{equation*}
      A_i\to C_i,\quad C_i\to B_i,\quad
      B_i\to A_{i+1},\quad B_{i+1}\to A_i\qquad (i\in\N).
\end{equation*}
From any $B_i$ one can reach both neighbouring $B$'s when present, and from $B_0$ one can reach $A_0$ via $B_1$. This graph is strongly connected. In the other rules assign a different $C_i$ to each incidence of an atom, using a numerical code for the rule, side and position. Membership of any one copy in a closed subset implies membership of all copies by finite paths. Thus direct image and inverse image under the projection to atoms give mutually inverse correspondences on closed subsets and preserve pointed generation.
Each $A_i$ and $B_i$ has at most three link incidences. Each $C_i$ has two link incidences and at most one further incidence.

Finally pad every conclusion of size zero or one to size two with distinct private symbols. No such symbol occurs in a premise.
Every model of the preceding system is a model of the padded system when all new symbols are omitted. From a generating set for the latter retain by bounded Separation just the members disjoint from the set of padding symbols. These are models of the preceding system and suffice for all its tests, since a refinement of a test omitting the new symbols still omits them. The incidence bound persists. All transformations use tagged numerical codes and finite lists, so the external presentations remain computable.
By Theorem~\ref{negative} no generating set for the final system can exist internally.
\end{proof}

Allowing repeated inputs is essential to this statement about $\NID_2$. With two distinct inputs in every rule, all singleton subsets would be closed and would generate.

There is also a sharp change on the output side. In $\CZF$, for finitary rules whose conclusions are subsingletons, start at each $s\in S$ with $D_0(s)=\{s\}$ and recursively form
\begin{equation*}
 D_{j+1}(s)=D_j(s)\cup
 \bigcup\{B:(A,B)\in R,\ A\subseteq D_j(s)\}.
\end{equation*}
If a closed $M$ contains $s$, then $D_j(s)\subseteq M$ for every $j$, since one witness in a subsingleton accounts for its whole content.
A finite premise in $D(s)=\bigcup_jD_j(s)$ occurs at one stage, by finite induction on a presentation. The witness supplied by $M$ therefore lies in the next stage. Hence $D(s)$ is closed in this case. Keep just the closed $D(s)$ by bounded Separation.
This generates, even when some conclusions are empty.

\section{Interpretation over ordinary set theory}\label{class}

Lubarsky~\cite[\S2]{L} uses set codes for Kripke sets on the class of ordinals in separating Subset Collection from Power Set. In the sheaf construction of Streicher and Simpson~\cite{SS}, countably generated subpresheaves restrict the hierarchy used to interpret sets. Here the restriction falls on the coefficients of names. The truth of a formula with unbounded quantifiers may involve arbitrarily late coordinates. Fullness depends on being able to replace such local choices by a family whose coefficients were bounded in advance.

We remove $\kappa$ from the metatheory. A small family now means a set. A point, a basic open, a support and a name must each have a set code, although the collection of all points or all names may be proper. We first specify enough points in each space to carry out the geometric arguments.

\subsection{Uniform tails in the tree space}

Use all ordinals as layers and use~\eqref{growth} with the specified successor choice. Use tagged tuples $(\alpha,n,r,\xi)$, $\xi<\theta_\alpha$, for positive ranks, and tagged words for rank zero. These disjoint vertex sets are uniformly definable without making a class of choices.

A chart has set many requirements with the same local bounds as before and is therefore bounded in layer order. Every initial segment and its topology are sets. Quantifying over arbitrary assignments of data at all ordinals would be second-order.
We give set codes for enough points and check that the proof uses only such points.

Code a supported open by $(\delta,O)$ with $O\in\OO(T_{<\delta})$. For a set of such codes take any ordinal above all their cutoffs and pull the opens back to that stage. The auxiliary space $P_k$ and its topology are also sets. Its charts lift to charts on $T_{<k+1}$. A point code for the whole space consists of an ordinal $\eta$, the data on layers below $\eta$, and the following tail prescription.
\begin{enumerate}
\item Every tree from $\eta$ on is full. All allowed arrows between two layers at least $\eta$ are present.
\item For each $(n,r)$ specify a nonempty label and a set of incoming sources below $\eta$. Use this same label and exactly this same set of earlier sources for every vertex in $V_{\beta n r}$ at every $\beta\ge\eta$.
\end{enumerate}
Only codes satisfying the point conditions of Section~\ref{sec:points} are used. Validity and chart membership are first-order definable on these set codes. Multiple codes for the same data cause no difficulty, since chart membership is identical. To move the cutoff to $\eta'>\eta$, expand the old prescription on $[\eta,\eta')$. Keep the prescribed label of each type. If $I_{nr}$ was the old set of early sources for type $(n,r)$, its new value is
\begin{equation*}
 I'_{nr}=I_{nr}\ \cup\
       \bigcup_{\eta\le\alpha<\eta'}\ \bigcup_{s>r}V_{\alpha n s}.
\end{equation*}
Indeed the intervening layers now count as early layers. Every allowed arrow from one of them into the new tail was present in the old tail. Simply retaining $I_{nr}$ would lose those arrows, even at the greatest point.

The greatest extensions of Lemma~\ref{proj} have such codes, so projection of a chart still gives exactly its retained chart.
In Proposition~\ref{neg}, take the depthwise realizations of Lemma~\ref{exception} only on the chosen set segment. Extend by the greatest extension after the depths have been fixed. The finiteness of each $H_n$ concerns layer $\gamma$ in that segment, so arbitrary later occurrences of $b_n$ are harmless. Changing $J_\gamma$ inside the segment preserves this form of code.

\begin{lemma}\label{tail}
Fix the data of Lemma~\ref{refine} with coded $t$. After any initial segment of the construction satisfying the source and exit conditions of that proof, the next test point $y$, if required, can be chosen with a uniform tail.
\end{lemma}
\begin{proof}
Take $\eta>k$ past the tail cutoff of $t$, the support of $W$ and every layer mentioned in earlier extra requirements. There are no forbidden vertices at or above $\eta$. At source layers $k\le\alpha<\eta$ take the selected families in $D$ as in the proof. For target layers $\beta\ge\eta$ these choices are independent of $\beta$ by the least-rank prescription and the tail condition on $t$. For $\alpha\ge\eta$ include every allowed arrow to a later layer. Every such arrow lies in a full common family of its own source rank in $t$. The routing argument of Lemma~\ref{refine} is unchanged.

In the generating graph, all direct entrances from below $\eta$ into the tail now depend only on the individual source vertex and the target type. A path to a vertex of rank $r$ at $\beta\ge\eta+1$ from below $\eta$ either enters the tail directly at rank $r$, or enters at some rank $s>r$ and then descends in rank. In the second case its part in the tail can be replaced by an entrance at layer $\eta$ of rank $s$ and a single arrow to the target.
The same argument works at every target of this type from $\eta+1$ on. Arrows from layer $\eta$ to these targets are already all allowed ones. Hence the transitive closure has uniform incoming sets from below $\eta+1$. All initial bits used in propagation originate below $\eta$, so the labels are uniform by the same argument. The trees are full on the tail.
Thus a single representative target of each type at layer $\eta+1$ determines the incoming set and label for the entire remaining tail. This gives a code with cutoff $\eta+1$.

All data up to this cutoff can be calculated with sets.
Equivalently, finite paths to a given vertex are tested within its bounded initial segment. The generating arrows $D$ on all layers are described by a formula in the parameters of the step. They are never required as a set. There is no class choice in their construction.
\end{proof}

The shift from $\eta$ to $\eta+1$ can be necessary for this construction. Take the greatest point for $t$, take $W$ and the sole $A_i$ unrestricted, and consider the first step with $\eta=k+1$. Fix a depth. From a source of rank $2$ at $k$, the least-rank prescription gives arrows to all targets of rank $1$ at $\eta$, but none to rank $0$ there. No intermediate layer is available. At $\eta+1$ the same source reaches every target of rank $0$ through layer $\eta$. Thus the incoming data at the first tail layer cannot in general serve as the data at all later layers.

\subsection{Set supports in the space of marked subsets}

Replace $C$ by $\N\times\Ord$. A point consists of a base $x\in X^\N$ and a \emph{set} of active coordinates with their values in $Y$ over the specified bases. All other coordinates are understood to be bottom. Points are therefore sets. Basic boxes still have finite codes. For every set $D$ of coordinates, the space $T_D$ is a set, and the projection to it is open and onto, by the same finite-box argument. In particular $b_D$ is defined on a set. A supported open is coded by a pair $(D,O)$ with $D$ a set and $O\in\OO(T_D)$. Open codes on different supports can be compared on the union support, by surjectivity. All assertions of Lemma~\ref{low} use only finitely many prescribed fresh active coordinates and arbitrary old values in a set. The points witnessing surjectivity there are legitimate points in the new sense.

In fact $L$ is a set. Its members have active coordinates only in $D$ and in a fixed finite set outside $D$. The same fibre count applies. A set of coordinates still misses some ordinal in every column, and the changes at the apex and in the map $\beta$ of Theorem~\ref{negative} preserve the set bound on active coordinates.

\subsection{Definability and soundness}
A name is now an arbitrary set of pairs of earlier names and supported open codes. This is a definable condition on sets, checked on the set of nodes reachable by following first entries of pairs.
The relation of immediate subnames is well founded by ordinary foundation in the metatheory. The union of all the supports on these nodes is a set. For a tuple of names, compute the atomic truth values by ordinary set recursion on the set of their subnames, using opens on their common support. Lifting to a larger support commutes with the computation by openness and continuity.
This supplies uniform first-order definitions of atomic forcing. In particular, no rank bound on the names tested by a quantifier is required to evaluate a single atomic instance.

For each fixed formula define the class of points forcing it by external recursion on that formula. Conjunction and disjunction are intersection and union. Implication at $t$ means that a basic open through $t$ has every point forcing the antecedent also forcing the consequent. Existential quantification at $t$ means that some name witnesses the formula there. Universal quantification at $t$ means that some basic open through $t$ forces the formula for all names at every point of that open. All quantifiers in these definitions range over sets, including names, points and basic open codes.
Each resulting predicate defines an open class. An existential witness at a point works on some basic neighbourhood because the matrix defines an open class. For the universal quantifier the order of the quantifiers is essential. Writing $F_\varphi(t,a)$ for the point predicate of the matrix, the clause is
\begin{equation*}
 F_{\forall x\,\varphi}(t)
 \ \longleftrightarrow\
 (\exists W\ni t)(\forall a)(\forall u\in W)\ F_\varphi(u,a),
\end{equation*}
where $W$ ranges over basic codes and $a$ over name codes. The same $W$ works at each of its points. Allowing a different neighbourhood for each $a$ would compute a pointwise intersection, which need not be open.

The equality and substitution argument, and~\eqref{bounded}, now work on basic opens. Equivalently, for opens $A,B,C$ given by fixed formulas one has $A\cap B\subseteq C$ iff $A\subseteq (B\Rightarrow C)$, and a basic open lies in a universal truth class iff it is in each instance. These facts give the usual induction on each fixed intuitionistic derivation. For a bounded formula use~\eqref{bounded} to compute on a common set support throughout. Thus bounded Separation still produces a name. This argument never quantifies over a completed set of all truth classes and needs no uniform truth predicate for arbitrary formulas of the metatheory.

\subsection{Collecting witnesses without global choice}

The only choices in the refinement argument that can range over a proper class are choices of set codes. We record the form of recursion that we need.

\begin{lemma}\label{histories}
Fix a first-order formula $P(h,u)$ with set parameters and an ordinal $\mu$. Call a sequence $h$ of length $\xi\le\mu$ legal if $P(h|_\zeta,h(\zeta))$ holds at each $\zeta<\xi$. If every legal sequence of length $<\mu$ has a legal one-step extension, there is a legal sequence of length $\mu$.
\end{lemma}
\begin{proof}
By set recursion choose ordinals $\rho_\xi$ for $\xi<\mu$. Given the earlier bounds, the legal sequences of length $\xi$ in
$\prod_{\zeta<\xi} V_{\rho_\zeta}$ form a set $S_\xi$ by Separation, including at limit stages. Here $V_\rho$ denotes the cumulative hierarchy of the metatheory. For each $h\in S_\xi$ let $\nu(h)$ be the least ordinal with a $u\in V_{\nu(h)}$ satisfying $P(h,u)$. It exists by the extension hypothesis and is unique. Put
\begin{equation*}
          \rho_\xi=\sup\{\nu(h)+1:h\in S_\xi\}.
\end{equation*}
Replacement for this fixed formula justifies the bound. Well-order the set $\bigcup_{\xi<\mu} V_{\rho_\xi}$ once. At step $\xi$ use the first permitted $u$ in $V_{\rho_\xi}$. At a limit, the union of the earlier sequences is legal since each of its steps already occurred. Thus the recursion stays within the prescribed bounds through $\mu$.
\end{proof}

In the class version of Lemma~\ref{refine} the row set $I$ still satisfies $|I|<\theta_k$. The possible $h$ may range over a proper class. We require fixed formulas $K(i,h)$ for admissibility and $P(i,h,u)$ for membership of a coded point $u$ in $U_{ih}$, allowing set parameters. In particular the condition $H\subseteq U_{ih}$ is a first-order assertion about codes. No open class is stored in a history.

Apply Lemma~\ref{histories} to the well-ordered set of pairs $(i,z)$ in Lemma~\ref{refine}. A move records a cover index, the witnessing chart and the data used to obtain~\eqref{stepchart}, including the extra sources and exits. Legality requires the construction at that step, with the forbidden sets computed from the earlier moves. For every legal history the layer bounds still hold, and Lemma~\ref{tail} supplies a coded test point. The definable cover then gives an index and a basic chart through this point. All remaining selections in that step are over sets. Thus every legal history extends, even for the covers indexed by arbitrary names in Strong Collection. The argument is applied separately to each formula defining the cover.

In $\Mk$, for a definable cover of a supported open, collect one basic witness patch and its associated data at each point of the bottom section over the projected open. External Collection on a set, followed by ordinary Choice, suffices. The construction in Proposition~\ref{markplus} likewise makes choices over a set of old points. Images of intersections with $L$ are sets by Separation and Replacement. For $\RRS$ take $\mu=\omega$ in Lemma~\ref{histories}. Fix the starting chart, its point and the relation formula. A move records the next name and neighbourhood, together with the cut in the tree case. The one-step constructions work after any legal finite history. Proposition~\ref{treeplus} supplies the common chart in $\Tr$, and in $\Mk$ the starting box works throughout.

For each fixed $\lambda$ and family of coefficients $\mathcal H$ the names $D(\lambda,\mathcal H)$ form a set by recursion through $\lambda$. In $\Mk$ recode each coefficient $(D',O')$ of the given names on their common support $D$ as $(D,\rho^{-1}O')$, where $\rho:T_D\to T_{D'}$ is restriction. Recursing over subnames gives everywhere equal names without increasing their ranks. In $\Tr$ the splitting into charts in Proposition~\ref{treeplus} already achieves this change of support. Use one fixed supporting stage for the codes in $\mathcal H$, performing intersections and coding the top open there. This ensures that the internal union and check ordinals in Proposition~\ref{common} have representatives using precisely these codes. The entry equations give equality on every open before and after recoding. Substitution therefore preserves all the earlier successor assertions in an iteration of Lemma~\ref{rrs}. The table family for Fullness is a set too. In Theorem~\ref{positive} the iteration takes place inside a set of names and uses the set $L$. All the schemes used above are thus verified instance by instance.

If a fixed proof from either of the indicated theories contradicted the corresponding negative instance, its finitely many formulas and axiom instances would translate into a contradiction in $\ZFC$. In each case the coded space is inhabited and no nonempty basic open forces generation for the given system. This proves the syntactic conclusions of Theorem~\ref{main}. Conversely, classical $\ZFC$ satisfies all of NID by Power Set, and satisfies the supplementary principles as well. For example, the sets of hereditary size below sufficiently large regular cardinals give union-closed regular extensions, and Choice gives both reflection and multiple choice.

\section{Consequences for relations}\label{relations}

\subsection{Weak equalisers}
In the category $\mathbf{Rel}$ of sets and relations, composition is relational composition. On $S=2^{<\omega}$ let $p$ send each nonempty word to its predecessor, with no output at the root. Put $q=p\cup\mathrm{id}_S$.
\begin{corollary}
In $\Tr$, the pair $p,q$ has no weak equaliser in $\mathbf{Rel}$.
\end{corollary}
\begin{proof}
Internally, a subset $M$ viewed as a relation $1\to S$ equalises $p,q$ exactly when $M\subseteq p[M]$, i.e.\ when $\mathrm{cl}(M)$ holds. If $e:E\to S$ were a weak equaliser, every row $e[\{x\}]$ would be closed. The rows form a set by bounded Separation and Replacement. A factorisation of $M$ through $e$ writes $M$ as a union of such rows, each of them contained in $M$. This would give $\Bin$.
\end{proof}

In $\Mk$ every pair has a weak equaliser. For relations $p,q:S\to B$ the condition $p[M]=q[M]$ amounts to a pair of implications for each $b\in B$. A hit on $p^{-1}(b)$ requires a hit on $q^{-1}(b)$ and conversely. These are unary rules, one for each possible witness to the antecedent. If $G$ generates, the membership relation $G\to S$ equalises the pair. For any equalising relation from $D$, relate $d\in D$ to all generators contained in its row. The composite recovers that row by generation. This is the weak equaliser characterization of~\cite[Propositions~8 and~10, Theorem~14]{H}.

\subsection{Equivalence relations on finite blocks}

For $k=2,3$ consider the assertion $Q_k$ that for all sets $I,B$ and relations $f,g$ from $I\times k\times k$ to $B$, the class of $M\subseteq I\times k\times k$ satisfying $f[M]=g[M]$ with every $M_i$ an equivalence relation on $k$ is set-generated. Here $M_i=\{(a,b)\in k^2:(i,a,b)\in M\}$.

\begin{proposition}
Over $\CZF$, $Q_2\leftrightarrow\NID_1$ and $Q_3\leftrightarrow\NID_2$. The interpretation $\Mk$ validates $Q_2\land\neg Q_3$.
\end{proposition}
\begin{proof}
Equality of relational images is a pair of hit implications for each column. A hit on $U$ implying a hit on $V$ is given by one column with inverse images $U\cup V,V$, and can also be written as one unary rule per element of $U$. Reflexivity is nullary, symmetry unary, and transitivity binary. On two points reflexivity and symmetry alone imply transitivity, by cases on the three vertices. Nullary conditions for pointed generation are handled by a rule from every atom and retaining the inhabited generators. This proves the implications from the two NID axioms.

Conversely, for $Q_2$ take one block per atom $s$. Encode membership by its $01$ edge, translating each rule as a hit implication. Every model lifts by adding the diagonal and both directions of the selected edges. Refine through the specified edge and project back. For three points use atom blocks and one extra block for every ordered presentation $(r,a,b)$ of each binary premise $A_r=\{a,b\}$. Taking all presentations avoids a choice of order.
With $p_s$ the $01$ edge in the atom block, require in this rule block
\begin{equation*}
          01\ \longleftrightarrow\ p_a,\qquad
          12\ \longleftrightarrow\ p_b,\qquad
          02\ \longrightarrow\ \bigvee_{z\in B_r}p_z .
\end{equation*}
These are hit implications. Projection gives a model by transitivity.
Lift a model with the symmetric $02$ pair present exactly when both inputs belong, the prescribed $01,12$ pairs in both directions, and the diagonal. This is transitive by finite case analysis, without deciding input membership. Atom blocks have only the diagonal and the selected symmetric $01$ pair. Refinement through the atom edge and projection give the required generation. The final claim follows by Theorems~\ref{positive} and~\ref{negative}.
\end{proof}

In particular one may apply this reduction to Corollary~\ref{localfin}, with the ordered presentations given by the external codes. It gives a fixed countable instance of $Q_3$ whose class has no generating set internally. Each hit implication uses at most three edges in the union of its two inverse images.

\printbibliography
\end{document}